\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Threshold Secret Sharing in Lean~4: Shamir's Scheme, Lagrange Interpolation, and Information-Theoretic Perfect Secrecy}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a complete, self-contained, zero-import Lean~4.37.1 formalization (\texttt{ShamirSecret.lean}, namespace \texttt{ShamirSecret}) of Shamir's $(t,n)$-threshold secret sharing scheme over prime fields $\mathbb{F}_p$ and its exact information-theoretic perfect secrecy. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) elementary number theory via the extended Euclidean algorithm, yielding B\'ezout's identity, Euclid's lemma, and modular multiplicative inverses; (ii) the prime field $\mathbb{F}_p$ with all field axioms, the integral domain property, and a duplicate-free enumeration of all $p$ elements; (iii) univariate polynomials over $\mathbb{F}_p$ with Horner evaluation, ring operations, synthetic division by linear factors, polynomial associativity, linear-factor cancellation, and the factor theorem; (iv) the polynomial root bound (a nonzero polynomial of degree at most $d$ has at most $d$ distinct roots) and the polynomial identity theorem; (v) explicit Lagrange interpolation establishing existence, uniqueness among degree-$< t$ polynomials, and the closed-form secret-at-zero weight formula; (vi) Shamir's $(t,n)$-threshold scheme, proving exact polynomial and direct linear-combination reconstruction from any $t$ distinct shares, the exact singleton theorem and equal-count perfect secrecy for $t-1$ shares, generalized equal-count secrecy for any $k \le t - 1$ shares via an additive shift bijection, and the exact multiplicity theorem showing that every candidate secret $s \in \mathbb{F}_p$ is consistent with exactly $p^{t-1-k}$ polynomials of degree $< t$ for any $k \le t - 1$ shares at distinct nonzero points and any prime $p$ (via factorization by the vanishing polynomial); and (vii) corollaries covering additive and scalar homomorphism, proactive zero-secret resharing, additive $(n,n)$-threshold secret sharing, the $t=1$ replication boundary case, and a concrete $(3,5)$ scheme over $\mathbb{F}_{11}$. All 45 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
Threshold secret sharing, introduced independently by Shamir~\cite{shamir1979} and Blakley~\cite{blakley1979}, enables a dealer to split a secret $s$ into $n$ shares distributed among $n$ participants such that any $t$ or more shares reconstruct $s$, while any subset of fewer than $t$ shares reveals zero information about $s$ in the strict information-theoretic sense~\cite{shannon1949,stinson2018}. Shamir's construction achieves this via polynomial evaluation and interpolation over a finite field $\mathbb{F}_p$: the secret sits at the constant term $s = f(0)$ of a polynomial $f(X) \in \mathbb{F}_p[X]$ of degree less than $t$, and participants receive pairs $(x_i, f(x_i))$ at distinct nonzero evaluation points $x_i \in \mathbb{F}_p \setminus \{0\}$.

This manuscript documents a self-contained, single-file, zero-import Lean~4.37.1 formalization (\texttt{ShamirSecret.lean}, namespace \texttt{ShamirSecret}, 2{,}265 lines, 94{,}348 bytes). Every algebraic primitive, combinatorial count, interpolation theorem, and secrecy proof is verified directly by the Lean~4.37.1 kernel~\cite{moura2021} using only Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 45 key declarations are archived in \texttt{anc/verification.log}.

\section{Elementary Number Theory and Prime Fields $\mathbb{F}_p$}

We define primality for natural numbers directly as
\[
\mathrm{IsPrime}(p) \;:=\; 2 \le p \;\wedge\; \forall d \in \mathbb{N},\; d \mid p \implies d = 1 \vee d = p.
\]
From the recursive extended Euclidean algorithm \texttt{extGcd}, proved by strong induction on its first argument (\texttt{extGcd\_spec}), we establish:
\begin{itemize}
\item \textbf{B\'ezout's identity (\texttt{prime\_bezout}):} If $p$ is prime and $p \nmid a$, then there exist $x, y \in \mathbb{Z}$ such that $a x + p y = 1$.
\item \textbf{Euclid's lemma (\texttt{prime\_dvd\_mul}):} If $p$ is prime and $p \mid a b$, then $p \mid a$ or $p \mid b$.
\item \textbf{Modular inverse (\texttt{mul\_modInvNat\_eq\_one}):} Defining $\mathrm{modInvNat}(p, a) \in \{0, \dots, p-1\}$ by reducing the B\'ezout coefficient modulo $p$, we have $(a \cdot \mathrm{modInvNat}(p, a)) \bmod p = 1$ whenever $p \nmid a$.
\end{itemize}

Wrapping primality in a proposition-valued typeclass \texttt{Prime p}, we instantiate prime witnesses for $p \in \{2, 3, 5, 7, 11\}$ (\texttt{isPrime\_2} through \texttt{isPrime\_11}) and represent the prime field canonically as $\mathrm{Fp}\,p := \mathrm{Fin}\,p$ equipped with modular addition, negation, subtraction, multiplication, inversion, and division. The formalization proves all abelian group and commutative ring axioms, existence of multiplicative inverses for every nonzero element (\texttt{Fp.mul\_inv\_cancel}), the integral domain law
\[
a b = 0 \implies a = 0 \vee b = 0 \qquad (\texttt{Fp.eq\_zero\_or\_eq\_zero\_of\_mul\_eq\_zero}),
\]
and constructs a duplicate-free exhaustive enumeration \texttt{Fp.allFp p} of exact length $p$ (\texttt{Fp.allFp\_length}, \texttt{Fp.allFp\_nodup}, \texttt{Fp.mem\_allFp}).

\section{Univariate Polynomials and Horner Evaluation}

Univariate polynomials over $\mathbb{F}_p$ are represented as coefficient lists \texttt{Poly p := List (Fp p)}, where $[a_0, a_1, \dots, a_d]$ denotes $\sum_{k=0}^{d} a_k X^k$. The coefficient extractor \texttt{Poly.coeff} returns $0$ beyond the list length, and extensional equality is defined by
\[
\mathrm{Equiv}(f, g) \;:=\; \forall k \in \mathbb{N},\; \mathrm{coeff}(f, k) = \mathrm{coeff}(g, k).
\]
Equal-length equivalent polynomials are strictly equal as lists (\texttt{Poly.eq\_of\_equiv\_of\_length\_eq}). The helper \texttt{Poly.padTo t f} produces the canonical length-$t$ representative matching \texttt{f} on all coefficients whenever $|f| \le t$.

\begin{definition}[Horner Evaluation]
For $f \in \mathrm{Poly}\,p$ and $x \in \mathbb{F}_p$, Horner evaluation is defined recursively by
\[
\mathrm{eval}([], x) := 0, \qquad \mathrm{eval}(a :: \mathit{as}, x) := a + x \cdot \mathrm{eval}(\mathit{as}, x).
\]
\end{definition}

In particular, $\mathrm{eval}(f, 0) = \mathrm{coeff}(f, 0)$ (\texttt{Poly.eval\_zero\_eq\_coeff\_zero}). We define addition (\texttt{Poly.add}), negation (\texttt{Poly.neg}), subtraction (\texttt{Poly.sub}), scalar multiplication (\texttt{Poly.scale}), multiplication by $X$ (\texttt{Poly.shiftX}), polynomial multiplication (\texttt{Poly.mul}, matching on both empty cases so that $f \cdot [] = [] \cdot g = []$), and monic linear factors $\mathrm{linearFactor}(r) := [-r, 1]$ representing $X - r$. Evaluation is proved to be a ring homomorphism: \texttt{Poly.eval\_add}, \texttt{Poly.eval\_neg}, \texttt{Poly.eval\_sub}, \texttt{Poly.eval\_scale}, \texttt{Poly.eval\_mul}, and \texttt{Poly.eval\_linearFactor}.

We also establish congruence of multiplication (\texttt{Poly.mul\_congr}), distributivity (\texttt{Poly.mul\_add\_left\_equiv}), scalar and shift compatibility, and coefficientwise associativity:
\[
\mathrm{Equiv}\bigl((f \cdot g) \cdot h,\; f \cdot (g \cdot h)\bigr) \qquad (\texttt{Poly.mul\_assoc\_equiv}).
\]

\begin{theorem}[Synthetic Division and Factor Theorem]
Define Horner synthetic division by
\begin{align*}
\mathrm{divByLinear}([], r) &= \mathrm{divByLinear}([a], r) = [], \\
\mathrm{divByLinear}(a :: b :: \mathit{bs}, r) &= \mathrm{eval}(b :: \mathit{bs}, r) :: \mathrm{divByLinear}(b :: \mathit{bs}, r).
\end{align*}
Then $|\mathrm{divByLinear}(f, r)| = |f| - 1$ (\texttt{Poly.divByLinear\_length}), and coefficientwise:
\begin{enumerate}
\item $f \equiv (X - r)\cdot \mathrm{divByLinear}(f, r) + [\mathrm{eval}(f, r)]$ (\texttt{Poly.divByLinear\_spec}).
\item If $\mathrm{eval}(f, r) = 0$, then $f \equiv (X - r)\cdot \mathrm{divByLinear}(f, r)$ (\texttt{Poly.factor\_theorem}).
\item For any $q \in \mathrm{Poly}\,p$, $\mathrm{divByLinear}((X - r)\cdot q, r) \equiv q$ (\texttt{Poly.divByLinear\_mul\_linear\_equiv}).
\end{enumerate}
\end{theorem}

In addition, downward induction from the length bound yields cancellation of any monic linear factor: if $(X - r) u \equiv (X - r) v$, then $u \equiv v$ (\texttt{Poly.cancel\_linearFactor}).

\section{Polynomial Root Bound and Identity Theorem}

\begin{theorem}[Polynomial Root Bound]
Let $p$ be prime, $d \in \mathbb{N}$, and $f \in \mathrm{Poly}\,p$ be a nonzero polynomial such that $\mathrm{coeff}(f, i) = 0$ for all $i > d$. For any duplicate-free list $\mathit{xs}$ of elements of $\mathbb{F}_p$ with $\mathrm{eval}(f, x) = 0$ for all $x \in \mathit{xs}$, we have
\[
|\mathit{xs}| \le d \qquad (\texttt{Poly.root\_bound}).
\]
\end{theorem}
\begin{proof}
By induction on $d$ and case analysis on $\mathit{xs}$. For $d = 0$, a nonzero constant cannot vanish at any point. For $d + 1$ and $\mathit{xs} = r :: \mathit{rs}$, apply \texttt{Poly.factor\_theorem} to obtain $f \equiv (X - r) q$ where $q = \mathrm{divByLinear}(f, r)$ satisfies $\mathrm{coeff}(q, i) = 0$ for all $i > d$ (\texttt{Poly.coeff\_divByLinear\_eq\_zero\_of\_high}) and is nonzero. For every $x \in \mathit{rs}$, $x \ne r$ gives $x - r \ne 0$, so the integral domain law implies $\mathrm{eval}(q, x) = 0$. The induction hypothesis yields $|\mathit{rs}| \le d$, hence $|\mathit{xs}| \le d + 1$.
\end{proof}

Immediate corollaries are:
\begin{itemize}
\item \texttt{Poly.isZero\_of\_many\_roots}: If $|f| \le t$ and $f$ vanishes on a duplicate-free list of at least $t$ points in $\mathbb{F}_p$, then $f$ is identically zero.
\item \texttt{Poly.equiv\_of\_agree\_on\_points} (Identity Theorem): If $|f|, |g| \le t$ and $\mathrm{eval}(f, x) = \mathrm{eval}(g, x)$ for all $x$ in a duplicate-free list of at least $t$ points, then $\mathrm{Equiv}(f, g)$. If $|f| = |g| = t$, then $f = g$ (\texttt{Poly.eq\_of\_agree\_on\_points}).
\end{itemize}

\section{Lagrange Interpolation}

Given a node list $\mathit{xs}$ and a node $x_i$, define the Lagrange basis polynomial
\[
\ell_{x_i}(X) := \prod_{x_j \in \mathit{xs} \setminus \{x_i\}} (x_i - x_j)^{-1} (X - x_j) \qquad (\texttt{Poly.lagrangeBasis}).
\]
When $\mathit{xs}$ is duplicate-free and $x_i \in \mathit{xs}$, we prove $|\ell_{x_i}| \le |\mathit{xs}|$, $\mathrm{eval}(\ell_{x_i}, x_i) = 1$, and $\mathrm{eval}(\ell_{x_i}, x) = 0$ for all $x \in \mathit{xs}$ with $x \ne x_i$. For a list of pairs $\mathit{pts} = [(x_i, y_i)]$, the interpolating polynomial is
\[
L_{\mathit{pts}}(X) := \sum_{(x_i, y_i) \in \mathit{pts}} y_i \cdot \ell_{x_i}(X) \qquad (\texttt{Poly.lagrangeInterp}).
\]

\begin{theorem}[Lagrange Interpolation: Existence and Uniqueness]
Let $\mathit{pts}$ be a list of $t$ pairs in $\mathbb{F}_p \times \mathbb{F}_p$ with pairwise distinct first coordinates. Then:
\begin{enumerate}
\item $|L_{\mathit{pts}}| \le t$ (\texttt{Poly.lagrangeInterp\_length\_le}) and $\mathrm{eval}(L_{\mathit{pts}}, x) = y$ for every $(x, y) \in \mathit{pts}$ (\texttt{Poly.lagrangeInterp\_eval}).
\item For any $f \in \mathrm{Poly}\,p$ with $|f| \le t$ satisfying $\mathrm{eval}(f, x) = y$ for all $(x, y) \in \mathit{pts}$, we have $\mathrm{Equiv}(f, L_{\mathit{pts}})$ (\texttt{Poly.lagrangeInterp\_unique}).
\item There exists a unique length-$t$ polynomial $f \in \mathrm{Poly}\,p$ interpolating all points in $\mathit{pts}$ (\texttt{Poly.lagrange\_exists\_unique}), namely $\mathrm{padTo}(t, L_{\mathit{pts}})$.
\end{enumerate}
\end{theorem}

Defining the Lagrange weight at zero $\lambda_i(0) := \mathrm{eval}(\ell_{x_i}, 0)$, we prove the closed-form product formula
\[
\lambda_i(0) = \prod_{x_j \in \mathit{xs} \setminus \{x_i\}} (x_i - x_j)^{-1}(-x_j) \qquad (\texttt{Poly.lagrangeCoeffAtZero\_eq\_prod})
\]
and the direct linear reconstruction formula
\begin{gather*}
\mathrm{eval}(L_{\mathit{pts}}, 0) = \sum_{(x_i, y_i) \in \mathit{pts}} y_i \cdot \lambda_i(0) =: \mathrm{reconstructAtZero}(\mathit{pts}) \\
(\texttt{Poly.eval\_lagrangeInterp\_zero\_eq\_reconstruct}).
\end{gather*}

\section{Shamir's $(t,n)$-Threshold Scheme and Perfect Secrecy}

To count polynomials of degree strictly less than $t$ without duplicates, we define the exhaustive list \texttt{allPolys p t} of all length-$t$ lists over $\mathbb{F}_p$, proving $|\mathrm{allPolys}\,p\,t| = p^t$ (\texttt{allPolys\_length}), duplicate-freeness (\texttt{allPolys\_nodup}), and exact membership $f \in \mathrm{allPolys}\,p\,t \iff |f| = t$ (\texttt{mem\_allPolys}). Given a dealing polynomial $f$ and participant identifiers $\mathit{ids}$, the share list is
\[
\mathrm{dealShares}(f, \mathit{ids}) := [(x, \mathrm{eval}(f, x)) \mid x \in \mathit{ids}].
\]

\subsection{Exact Threshold Reconstruction}

\begin{theorem}[Threshold Reconstruction]
Let $f \in \mathrm{Poly}\,p$ have length $|f| \le t$ and secret $s = \mathrm{eval}(f, 0)$. For any list $\mathit{shares}$ of $t$ valid shares with pairwise distinct $x$-coordinates:
\begin{enumerate}
\item $\mathrm{Equiv}(L_{\mathit{shares}}, f)$ (\texttt{shamir\_reconstruct\_poly}).
\item $\mathrm{eval}(L_{\mathit{shares}}, 0) = \mathrm{eval}(f, 0)$ (\texttt{shamir\_reconstruct\_secret}).
\item $\mathrm{reconstructAtZero}(\mathit{shares}) = \mathrm{eval}(f, 0)$ (\texttt{shamir\_reconstruct\_at\_zero}).
\end{enumerate}
In particular, any $t$ distinct shares drawn from $\mathrm{dealShares}(f, \mathit{ids})$ uniquely recover the secret $s$ via $\mathrm{reconstructAtZero}$ (\texttt{shamir\_threshold\_reconstruct}).
\end{theorem}

\subsection{Information-Theoretic Perfect Secrecy}

For any observed share list $\mathit{shares}$ and candidate secret $s \in \mathbb{F}_p$, define the filtered list of consistent degree-$< t$ polynomials:
\begin{multline*}
\mathrm{consistentPolys}(p, t, \mathit{shares}, s) := \\
\{\, f \in \mathrm{allPolys}\,p\,t \mid \mathrm{eval}(f, 0) = s \;\wedge\; \forall (x, y) \in \mathit{shares},\; \mathrm{eval}(f, x) = y \,\}.
\end{multline*}

\begin{theorem}[Exact Perfect Secrecy for $t - 1$ Shares]
Let $t \ge 1$ and let $\mathit{shares}$ consist of $t - 1$ shares at pairwise distinct nonzero evaluation points ($0 \notin \{x \mid (x, y) \in \mathit{shares}\}$). Then:
\begin{enumerate}
\item \textbf{Unique extension (\texttt{shamir\_consistent\_unique}):} For every candidate secret $s \in \mathbb{F}_p$, there exists a unique length-$t$ polynomial $f$ satisfying $\mathrm{eval}(f, 0) = s$ and agreeing with all $t - 1$ shares.
\item \textbf{Exact singleton count (\texttt{shamir\_consistent\_card\_eq\_one}):} $|\mathrm{consistentPolys}(p, t, \mathit{shares}, s)| = 1$ for every $s \in \mathbb{F}_p$.
\item \textbf{Equal-count secrecy (\texttt{shamir\_perfect\_secrecy\_exact}):} For all $s_1, s_2 \in \mathbb{F}_p$,
\[
|\mathrm{consistentPolys}(p, t, \mathit{shares}, s_1)| = |\mathrm{consistentPolys}(p, t, \mathit{shares}, s_2)|.
\]
\item \textbf{Total count (\texttt{shamir\_total\_consistent\_eq\_p}):} $\sum_{s \in \mathbb{F}_p} |\mathrm{consistentPolys}(p, t, \mathit{shares}, s)| = p$.
\end{enumerate}
\end{theorem}

We further prove two stronger theorems holding for \emph{any} number $k < t$ of observed shares (not merely $k = t - 1$), and for \emph{every} prime $p$ (even when $t > p$):

\begin{theorem}[Generalized Perfect Secrecy and Exact Multiplicity]
Let $\mathit{shares}$ be any list of $k < t$ shares at pairwise distinct nonzero evaluation points in $\mathbb{F}_p$. Then:
\begin{enumerate}
\item For all candidate secrets $s_1, s_2 \in \mathbb{F}_p$,
\begin{gather*}
|\mathrm{consistentPolys}(p, t, \mathit{shares}, s_1)| = |\mathrm{consistentPolys}(p, t, \mathit{shares}, s_2)| \\
(\texttt{shamir\_perfect\_secrecy\_lt}),
\end{gather*}
proved via the explicit additive shift bijection $g \mapsto g + \delta$ where $\delta$ is the unique degree-$< t$ polynomial satisfying $\delta(0) = s_2 - s_1$ and $\delta(x) = 0$ for all observed share points $x$.
\item For every candidate secret $s \in \mathbb{F}_p$,
\[
|\mathrm{consistentPolys}(p, t, \mathit{shares}, s)| = p^{t - 1 - k} \qquad (\texttt{shamir\_consistent\_card\_general}),
\]
proved via an explicit bijection with $\mathrm{allPolys}\,p\,(t - 1 - k)$ using the vanishing polynomial $Z(X) = X \prod_{(x, y) \in \mathit{shares}} (X - x)$ (\texttt{vanishPoly}) and repeated Horner division (\texttt{divAll}).
\end{enumerate}
\end{theorem}

Note the elegance of the second proof: given any fixed consistent polynomial $f_0$ for $(0, s)$ and $\mathit{shares}$, the map $g \mapsto \mathrm{divAll}(\mathit{rs}, g - f_0)$ and its inverse $h \mapsto f_0 + \mathrm{padTo}(t, Z \cdot h)$ form a strict bijection between $\mathrm{consistentPolys}(p, t, \mathit{shares}, s)$ and $\mathrm{allPolys}\,p\,(t - 1 - k)$ using only coefficientwise polynomial associativity (\texttt{Poly.mul\_assoc\_equiv}) and linear-factor cancellation (\texttt{Poly.divByLinear\_mul\_linear\_equiv}). Thus no assumption of the form $t \le p$ is required.

\section{Corollaries: Homomorphism, Proactive Resharing, and Additive Sharing}

\begin{itemize}
\item \textbf{Linear homomorphism (\texttt{shamir\_additive\_homomorphic}, \texttt{shamir\_scalar\_homomorphic}):} For all $f, g \in \mathrm{Poly}\,p$ and $c, x \in \mathbb{F}_p$, $\mathrm{eval}(f + g, x) = \mathrm{eval}(f, x) + \mathrm{eval}(g, x)$ and $\mathrm{eval}(c \cdot f, x) = c \cdot \mathrm{eval}(f, x)$, enabling local addition and scaling of shares.
\item \textbf{Proactive secret resharing (\texttt{shamir\_proactive\_reshare}, \texttt{shamir\_proactive\_reconstruct}):} Adding any refresh polynomial $r$ of length $t$ with $\mathrm{eval}(r, 0) = 0$ to a dealing polynomial $f$ of length $t$ with $\mathrm{eval}(f, 0) = s$ produces a length-$t$ polynomial $f + r$ with the same secret $s$, and any $t$ refreshed shares still reconstruct $s$ via \texttt{reconstructAtZero}.
\item \textbf{Additive $(n,n)$-threshold secret sharing:} Given $n - 1$ masks $\mathit{rs}$, define $\mathrm{additiveShare}(s, \mathit{rs}) := (s - \sum \mathit{rs}) :: \mathit{rs}$. The sum of all $n$ shares equals $s$ (\texttt{additive\_reconstruct}), while given any $n - 1$ shares $\mathit{obs}$ and any candidate secret $s \in \mathbb{F}_p$, there exists a unique missing share $x \in \mathbb{F}_p$ satisfying $x + \sum \mathit{obs} = s$ (\texttt{additive\_perfect\_secrecy\_unique}), yielding exact count $1$ (\texttt{additive\_perfect\_secrecy\_card\_eq\_one}) and equal counts for all $s_1, s_2 \in \mathbb{F}_p$ (\texttt{additive\_perfect\_secrecy\_equal}).
\item \textbf{Boundary case $t = 1$ (\texttt{shamir\_t1\_reconstruct}):} For a constant polynomial $[s]$, every single share equals $s$ and reconstructs $s$.
\item \textbf{Concrete $(3,5)$ instantiation over $\mathbb{F}_{11}$ (\texttt{shamir\_example\_F11}):} For $f(X) = 7 + 3 X + 5 X^2$ over $\mathbb{F}_{11}$ (secret $s = 7$), the two distinct $3$-share subsets at $\{1, 2, 3\}$ and $\{2, 4, 5\}$ both reconstruct $7$ via \texttt{reconstructAtZero}, while the $2$-share subset at $\{1, 2\}$ satisfies exact equal-count perfect secrecy for all $c_1, c_2 \in \mathbb{F}_{11}$.
\end{itemize}

\section{Verification Summary and Axiom Audit}

The complete formalization in \texttt{ShamirSecret.lean} was verified directly with Lean~4.37.1 on December~26, 2026 (\texttt{anc/verification.log}), exiting with status~0, zero errors, and zero compiler warnings. Source inspection confirms zero \texttt{import} statements, zero \texttt{sorry}s, zero \texttt{native\_decide} invocations, and zero custom axioms. Table~\ref{tab:axioms} summarizes the \texttt{\#print axioms} audit of all 45 checked declarations.

\begin{table}[ht]
\centering
\caption{Summary of \texttt{\#print axioms} audit across 45 declarations in \texttt{anc/verification.log}.}
\label{tab:axioms}
\begin{tabular}{@{}l r p{6.2cm}@{}}
\toprule
Axiom set & Count & Declarations \\
\midrule
\texttt{[propext, Classical.choice, Quot.sound]} & 42 & All main number-theoretic, field, polynomial, interpolation, secrecy, and corollary theorems \\
\texttt{[propext, Quot.sound]} & 1 & \texttt{allPolys\_nodup} \\
\texttt{[propext]} & 2 & \texttt{Fp.allFp\_length}, \texttt{allPolys\_length} \\
\midrule
Total audited declarations & 45 & 0 \texttt{sorryAx}, 0 custom axioms \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI Disclosure}
This manuscript and the accompanying Lean~4.37.1 formalization (\texttt{ShamirSecret.lean}) were created with the assistance of Google Gemini (Antigravity). All formal definitions, theorems, and proofs were mechanically checked by the Lean~4.37.1 kernel (Lean FRO), with the exact verification transcript and axiom audit recorded in \texttt{anc/verification.log}. No human authorship is claimed; the submitting contributor makes no independent claim of verifying every informal exposition step beyond the machine-checked formalization transcript.


\begin{thebibliography}{9}

\bibitem{shamir1979}
A.~Shamir,
\emph{How to share a secret},
Communications of the ACM \textbf{22} (1979), no.~11, 612--613.

\bibitem{blakley1979}
G.~R.~Blakley,
\emph{Safeguarding cryptographic keys},
Proceedings of the 1979 AFIPS National Computer Conference \textbf{48} (1979), 313--317.

\bibitem{shannon1949}
C.~E.~Shannon,
\emph{Communication theory of secrecy systems},
Bell System Technical Journal \textbf{28} (1949), no.~4, 656--715.

\bibitem{stinson2018}
D.~R.~Stinson and M.~B.~Paterson,
\emph{Cryptography: Theory and Practice}, 4th~ed.,
CRC Press, 2018.

\bibitem{moura2021}
L.~de~Moura and S.~Ullrich,
\emph{The Lean~4 theorem prover and programming language},
in Automated Deduction --- CADE~28, Lecture Notes in Computer Science \textbf{12699}, Springer, 2021, pp.~625--635.

\end{thebibliography}
\end{document}